\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=0.95in,right=0.95in,top=0.85in,bottom=0.90in,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,xcolor}
\usepackage[T1]{fontenc}
\usepackage{hyperref}
\definecolor{ink}{RGB}{23,56,80}
\hypersetup{pdftitle={The Rational Simplex Problem of Cheeger and Simons},colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\MT}{\operatorname{MT}}
\newcommand{\mot}{\mathrm{mot}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\repo}[2]{\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/#1}{#2}}
\newcommand{\oai}[2]{\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/#1-December-11-2026/paper.pdf}{#2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{hypothesisA}{Hypothesis A}
\newtheorem*{hypothesisB}{Hypothesis B}
\numberwithin{equation}{section}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.6ex plus -0.7ex minus -.1ex}{1ex plus .1ex}{\large\bfseries}}
\renewcommand\@seccntformat[1]{\csname the#1\endcsname.\enspace}
\makeatother
\begin{document}
\begin{center}
{\Large\bfseries The Rational Simplex Problem of Cheeger and Simons}\par
\vspace{4pt}
{\large\itshape Communicated by Mark Lewko}\par
\vspace{3pt}
{\small December 12, 2026}
\end{center}

\begingroup
\setlength{\leftskip}{1.6em}\setlength{\rightskip}{1.6em}\small
\noindent\textbf{Abstract.}
Assuming two results announced by OpenAI, we give a negative answer to the
rational simplex problem of Cheeger and Simons. Under these assumptions a
spherical tetrahedron with dihedral angles in \(\pi\Q\) occupies either a
rational or a transcendental fraction of \(S^3\), and we classify the
rational cases when at least three of the angles are right. In particular
the orthoscheme with angles \(60^\circ,108^\circ,60^\circ\) occupies a
transcendental fraction, and it gives a flat \(\SO(4)\) bundle on a closed
hyperbolic three-manifold whose secondary Euler invariant has infinite
order.\par
\endgroup

\section{Introduction}
A geodesic triangle on the unit two-sphere with angles
\(\alpha,\beta,\gamma\) has area \(\alpha+\beta+\gamma-\pi\). Thus a
triangle whose angles are rational multiples of \(\pi\) occupies a rational
fraction of the sphere. Cheeger and Simons \cite[\S8]{CS} asked whether the
same holds in \(S^3\). If the six dihedral angles of a spherical
tetrahedron are rational multiples of \(\pi\), must its volume be a
rational multiple of \(2\pi^2\)?

Simons's interest in the problem came from a question about flat bundles.
The secondary Euler invariant of a flat \(\SO(4)\) bundle over a closed
oriented three-manifold takes values in \(\R/\Z\), and Cheeger and Simons
showed that every element of \(\Q/\Z\) occurs
\cite[Proposition~8.17]{CS}. Can the invariant have infinite order? They
reported a theorem of Thurston \cite[Theorem~8.18]{CS} relating the two
questions. For all but finitely many tetrahedra as above, some such bundle
has invariant \(mV+r\) modulo \(\Z\), where \(V\) is the fraction of
\(S^3\) occupied by the tetrahedron, \(m\) is a nonzero integer and \(r\)
is rational.

In a 1998 interview \cite[p.~6]{S}, Simons recalled spending about a year
on the problem. ``I was driving Cheeger crazy,'' he said. He had
rediscovered a volume formula of Schl\"afli but could not prove that even
one of the fractions was irrational. ``Those kinds of things drove me out
of mathematics.''

We call a nondegenerate spherical tetrahedron \(T\) \emph{rational} if all
of its dihedral angles \(\theta_{ij}\) lie in \(\pi\Q\). Here
\(\theta_{ij}\) is the angle between faces \(i\) and \(j\). We write
$$F(T)=\frac{\vol(T)}{2\pi^2}$$
for the fraction of \(S^3\) occupied by \(T\). We associate to \(T\) a
graph on its four faces, in which \(i\) and \(j\) are joined by an edge
when \(\theta_{ij}\ne\pi/2\). Let \(G\) be the Gram matrix of the inward
unit normals to the faces, so that \(G_{ii}=1\) and
\(G_{ij}=-\cos\theta_{ij}\) for \(i\ne j\). The entries of \(G\) are real
parts of roots of unity, so they generate a totally real number field
\(k\).

Our main result is conditional on two statements from preprints of
OpenAI. The first is the period orbit bound \cite[Theorem~7.3]{P}. It
concerns the period matrix of a cohomology group over a number field
\(K\), of the kind specified in Section~\ref{sec:inputs}. The entries of
this matrix are the integrals of algebraic de Rham classes over rational
cycles. Let \(H\) be the identity component of the Zariski
closure of the image of the Galois group of \(K\) on the \(2\)-adic
cohomology. The bound asserts that \(H\) is defined over \(\Q\) in a
rational Betti basis, and that every polynomial relation over
\(\overline{\Q}\) among the entries of the period matrix persists when
the matrix is multiplied by any complex point of \(H\). The second is
the realization lemma \cite[Lemma~3.1]{Z}. It asserts that the
\(p\)-adic realization of mixed Tate motives over \(K\) is an exact
tensor functor compatible with the Betti realization, and that an
extension class coming from integral motivic cohomology is realized by a
Galois cohomology class with the expected reductions modulo powers of
\(p\). The precise statements are given in Section~\ref{sec:inputs} as
Hypotheses~A and~B.

\begin{theorem}\label{thm}
Assume the period orbit bound \cite[Theorem~7.3]{P} and the realization
lemma \cite[Lemma~3.1]{Z}, in the form of Hypotheses~A and~B of
Section~\ref{sec:inputs}. Then for every rational tetrahedron \(T\) in
\(S^3\), the number \(F(T)\) is either rational or transcendental.

Suppose in addition that at least three dihedral angles of \(T\) are right
angles. If the graph of \(T\) is disconnected, then \(F(T)\) is rational.
If the graph is connected, then the following conditions are equivalent.
\begin{enumerate}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item[\rm(i)] \(F(T)\) is rational.
\item[\rm(ii)] \(\det(\sigma G)>0\) for every embedding
\(\sigma:k\hookrightarrow\R\).
\item[\rm(iii)] The reflections in the faces of \(T\) generate a finite
group.
\end{enumerate}
\end{theorem}

Only the first assertion and the implication from (i) to (ii) depend on
the two hypotheses. The rationality of \(F(T)\) for a disconnected graph,
the equivalence of (ii) and (iii), and the implication from (iii) to (i)
are unconditional. They are proved in Section~\ref{sec:list}, where we
also list the angles for which (ii) holds.

The hypotheses are applied to periods of quadrics, as in the work of
Goncharov~\cite{G}. In suitable coordinates \(T\) is one of the sixteen
chambers into which the coordinate hyperplanes divide a real quadric
\(X\), and up to a common factor the volumes of the chambers are periods
of the cohomology of \(X\) relative to its coordinate hyperplane
sections. If \(F(T)\) is algebraic, then all sixteen volumes are
algebraic multiples of the volume of \(S^3\). These are linear relations
among periods, and by Hypothesis~A they persist under the group \(H\).
It follows that the vector of the sixteen volume fractions spans a line
preserved by \(H\). We deduce that this line is defined over \(\Q\), so
that \(F(T)\) is rational. The line is also preserved by the Galois
group, and Hypothesis~B allows us to lift it to a summand of the motive
of the pair. Such a summand can be compared at every embedding of \(K\)
into \(\C\), and we conclude that at each embedding the periods of the
volume form are rational multiples of a single number. When the graph
of \(T\) is a tree and some conjugate of \(G\) has negative determinant,
we exhibit two such periods whose ratio is not real. The geometric step, carried out in
Section~\ref{sec:negative}, is to close the new faces of a truncated
hyperbolic tetrahedron by chains with purely imaginary integrals.

A tetrahedron whose graph is a path is called an orthoscheme. For
orthoschemes, Dupont and Sah \cite{DS} related the problem to scissors
congruence. Assuming that volume and Dehn invariant determine scissors
congruence, Dupont \cite[Corollary~11.20]{D} deduced an irrationality
criterion in terms of hyperbolic conjugates. In
Section~\ref{sec:family} we treat the orthoschemes with angles
\(\pi/3,\pi t,\pi/3\), which include the example of the abstract.

\lead{AI usage.}
Mark Lewko proposed applying OpenAI's transcendence results to this
problem and guided the exposition. ChatGPT developed the argument and
drafted the paper over the course of several interactions. Claude
checked the argument, taking the two results of OpenAI as given, and
made various improvements to the exposition.

\section{The rational cases}\label{sec:list}
Let \(n_1,\dots,n_4\) be the inward unit normals to the faces of \(T\), so
that
$$T=\{y\in S^3:\ y\cdot n_j\ge0\ \text{for all }j\}.$$
The direction of a standard Gaussian vector in \(\R^4\) is uniformly
distributed on \(S^3\), so \(F(T)\) is the probability that such a vector
satisfies all four inequalities. Suppose first that the graph of \(T\) is
disconnected. Then the spans of the normals in its components are mutually
orthogonal, and the projections of the Gaussian vector onto these spans
are independent. Thus \(F(T)\) is a product of probabilities, one for each
component. A single vertex contributes \(1/2\), two vertices contribute
the fraction of a circle occupied by an arc, and three vertices contribute
the fraction of a two-sphere occupied by a spherical triangle. All of
these are rational by the hypothesis on the angles.

Suppose now that the graph is connected and that at least three dihedral
angles are right. The graph then has at most three edges, so it is a tree,
and it is either a path or a star. In the first case \(T\) is an
orthoscheme. We write \(\alpha,\beta,\gamma\) for the three remaining
angles, taken in order along the path in the first case. Expanding the
determinant gives
\begin{equation}\label{det}
 \det G=
 \begin{cases}
 \sin^2\alpha\,\sin^2\gamma-\cos^2\beta &\text{for a path},\\
 1-\cos^2\alpha-\cos^2\beta-\cos^2\gamma &\text{for a star}.
 \end{cases}
\end{equation}
Let \(\sigma\) be an embedding of \(k\) into \(\R\). The entry of
\(\sigma G\) on an edge of the graph is again, up to sign, the cosine of a
rational multiple of \(\pi\), and it is different from \(0\) and
\(\pm1\). Its absolute value therefore lies strictly between \(0\) and
\(1\). Deleting a vertex of degree at least two from the tree leaves at
most one edge, so \(\sigma G\) has a positive definite principal submatrix
of order three. Since \(\det G\ne0\), the determinant of \(\sigma G\) does
not vanish. Thus \(\sigma G\) is positive definite when
\(\det(\sigma G)>0\) and has signature \((3,1)\) otherwise.

We now prove the unconditional implications in Theorem~\ref{thm}. In the
basis \(n_1,\dots,n_4\) the reflection \(r_i\) in the \(i\)th face is
given by
$$r_in_j=n_j-2G_{ij}n_i.$$
The numbers \(2G_{ij}\) are sums of two roots of unity, so the matrices of
the reflections have entries in the ring of integers of \(k\). Assume
(ii). For each embedding \(\sigma\), applying \(\sigma\) to the entries of
the group generated by the \(r_i\) gives a group that preserves the
positive definite form \(\sigma G\). Hence the entries of all elements of
the group are bounded at every embedding. Only finitely many integers of
\(k\) satisfy such bounds, and so the group is finite. This proves that
(ii) implies (iii).

Conversely, suppose that the group is finite and fix an embedding
\(\sigma\). Applying \(\sigma\) to the entries gives a finite group of
real matrices, and averaging over it produces a positive definite
symmetric matrix \(B\) that it preserves. The image of \(r_i\) has the
eigenvalue \(-1\) on the line spanned by the \(i\)th coordinate vector,
and it fixes the hyperplane of vectors \(x\) with
\(\sum_j\sigma(G_{ij})x_j=0\). These two eigenspaces are orthogonal with
respect to \(B\), which gives \(B_{ij}=B_{ii}\,\sigma(G_{ij})\) for all
\(i\) and \(j\). By the symmetry of \(B\) we have \(B_{ii}=B_{jj}\)
whenever \(i\) and \(j\) are joined by an edge, and since the graph is
connected all the \(B_{ii}\) agree. Thus \(\sigma G\) is a positive
multiple of \(B\), and (ii) follows. Finally, a finite reflection group
divides the sphere into congruent chambers \cite{H}. The tetrahedron \(T\)
is a union of such chambers, so (iii) implies (i). The remaining
implication, from (i) to (ii), is proved in Section~\ref{sec:negative}.

It remains to list the angles for which (ii) and (iii) hold. Replacing an
obtuse angle by its supplement changes the sign of the corresponding
entry of \(G\). On a tree any such changes can be made by changing the
signs of some of the normals, which preserves the reflection group. We
may therefore assume that \(\alpha,\beta,\gamma\) are acute. Suppose that
the group is finite. Every edge of the tree shares a vertex with another
edge, and for two such edges the three reflections involved act on the
span of their normals. The two products of adjacent reflections are
rotations of this span about distinct axes. For an edge with angle
\(\pi r\), the order of the rotation is the denominator of \(r\) in lowest
terms, hence at least three. By the classification of finite subgroups of
\(\SO(3)\), a finite rotation group with two such axes is tetrahedral,
octahedral or icosahedral. Thus each edge has order \(3\), \(4\) or
\(5\).

The possible acute angles are therefore \(36^\circ\), \(45^\circ\),
\(60^\circ\) and \(72^\circ\). Their squared cosines are, respectively,
\((3+\sqrt5)/8\), \(1/2\), \(1/4\) and \((3-\sqrt5)/8\), so condition
(ii) amounts to the positivity of \eqref{det} for both signs of
\(\sqrt5\). For the star only \((60^\circ,60^\circ,60^\circ)\) passes this
test. For the path, a pair of end angles passes when the product of their
squared sines exceeds the squared cosine of the middle angle for both
signs. This leaves exactly ten triples up to reversal, which are as
follows.
$$
\renewcommand{\arraystretch}{1.18}
\begin{array}{c|l}
 \beta\text{ (degrees)} & (\alpha,\gamma)\text{ (degrees)}\\ \hline
 36 &(60,72),\ (72,72)\\
 45 &(60,60)\\
 60 &(36,60),\ (36,72),\ (45,60),\ (60,60),\ (60,72)\\
 72 &(36,36),\ (36,60)
\end{array}
$$
Each angle in either list can independently be replaced by its supplement.

\section{Chambers and relative periods}\label{sec:geo}
The four hyperplanes \(y\cdot n_j=0\) divide \(S^3\) into sixteen
chambers, one for each choice of the signs of the \(y\cdot n_j\). The
following observation holds for every rational tetrahedron in \(S^3\).

\begin{lemma}\label{lem:chambers}
If \(F(T)\) is algebraic, then each of the sixteen chambers occupies an
algebraic fraction of \(S^3\).
\end{lemma}
\begin{proof}
Two adjacent chambers differ in the sign of one of the four numbers
\(y\cdot n_j\), and their union is cut out by the other three
inequalities. Project a uniform point of \(S^3\) orthogonally onto the
span of the corresponding three normals and normalize. This preserves the
three signs and gives a uniform point of the unit two-sphere in that
span. Thus the fractions occupied by the two chambers add up to the
fraction of a two-sphere occupied by a spherical triangle whose angles
are among the \(\theta_{ij}\) and their supplements. This sum is
rational. Starting from \(T\) and changing one sign at a time, we see
that every chamber occupies a fraction of the form \(\pm F(T)+r\) with
\(r\) rational.
\end{proof}

The hypothesis of three right angles in Theorem~\ref{thm} cannot be
weakened to two, since the volume fraction can then be rational even when
the reflection group is infinite. Take the member of the family
\cite[Appendix~B, no.~37]{KR} with \(u=\pi/14\) and \(t=3\pi/7\). Up to
the labeling of the faces, its Gram matrix has
$$
 G_{12}=G_{34}=0,\qquad G_{13}=G_{23}=G_{14}=-G_{24}=a=\cos(3\pi/7).
$$
Its eigenvalues are \(1\pm\sqrt2\,a\), each with multiplicity two, so
\(G\) is positive definite. Exchanging \(n_1\) and \(n_2\) and replacing
\(n_4\) by \(-n_4\) preserves \(G\). Hence \(T\) is congruent to its
neighbor across the fourth face. As in the proof of
Lemma~\ref{lem:chambers}, the union of these two chambers occupies the
same fraction as a spherical triangle with angles
\(\pi/2,4\pi/7,4\pi/7\), which is \(9/56\). This gives \(F(T)=9/112\). On
the other hand, the first three reflections yield rotations of order
seven about distinct axes, so the group is infinite.

We now pass to coordinates in which the faces of \(T\) lie in the
coordinate hyperplanes. Let \(L\) be the matrix with rows
\(n_1,\dots,n_4\) and put \(x=Ly\), so that \(x_j=y\cdot n_j\) and
\(LL^t=G\). Define
$$
 q(x)=x^tG^{-1}x,\qquad X=\{q=1\},\qquad D=X\cap\{x_1x_2x_3x_4=0\}.
$$
Then \(q(Ly)=|y|^2\) for real \(y\). We identify \(S^3\) with \(X(\R)\)
and \(T\) with its chamber \(x_j\ge0\). Both \(X\) and \(D\) are defined
over \(k\). We refer to the coordinate hyperplanes \(x_j=0\), and to
their intersections with the quadrics below, as walls. On \(X\) we take
the algebraic three-form
$$
 \omega_x(v_1,v_2,v_3)=\det(x,v_1,v_2,v_3).
$$
Its pullback under \(L\) is \(\det L\) times the usual volume form on
\(S^3\). Using this parametrization to orient \(X(\R)\), we get
$$c=\int_{X(\R)}\omega=2\pi^2\det L\ne0,$$
and dividing the integral of \(\omega\) over a chamber by \(c\) gives the
fraction of \(S^3\) occupied by that chamber.

By a relative period we mean the integral of \(\omega\) over a rational
three-chain in \(X(\C)\) with boundary in \(D(\C)\). Since \(\omega\) is
closed and vanishes on each component of \(D\), the integral depends only
on the class of the chain in \(H_3(X(\C),D(\C);\Q)\). We claim that the
chambers form a basis of this group. To see this, write a point of
\(X(\C)\) as \(x+iy\) with \(x,y\) real. Then \(x^tG^{-1}y=0\) and
\(q(x)-q(y)=1\). Hence the maps
$$
 x+iy\ \longmapsto\
 \frac{x+ity}{\sqrt{1+(1-t^2)q(y)}}\qquad (1\ge t\ge0)
$$
retract the complex pair onto its real part, preserving every wall. Each
closed chamber is a three-ball, as one sees by projecting radially onto
an ordinary simplex. Collapsing all the walls to a point therefore leaves
a wedge of sixteen three-spheres, one for each chamber. This proves the
claim. Together with Lemma~\ref{lem:chambers} it shows that if \(F(T)\)
is algebraic, then every relative period divided by \(c\) is algebraic.

\begin{proposition}\label{prop}
Assume Hypotheses~A and~B of Section~\ref{sec:inputs}, and suppose that
\(F(T)\) is algebraic. Then \(F(T)\) is rational. Moreover, for every
embedding \(\sigma:k\hookrightarrow\R\), the relative periods of the
determinant form on the pair obtained by applying \(\sigma\) to the
equations of \((X,D)\) span a one-dimensional space over \(\Q\).
\end{proposition}

We defer the proof to Section~\ref{sec:proof}. The first assertion of
Theorem~\ref{thm} is immediate from the proposition. To rule out
algebraicity for a given \(T\), it is enough to find two relative periods
with nonreal ratio at a single embedding.

\section{A conjugate of negative determinant}\label{sec:negative}
Suppose that the graph of \(T\) is a tree and that \(\det(\sigma G)<0\)
for some embedding \(\sigma\). By changing the signs of coordinates along
the tree we may make all nonzero off-diagonal entries of \(\sigma G\)
negative. This preserves the walls and changes the determinant form at
most by a sign. Denote the resulting matrix by \(G'\) and put
$$
 A=(G')^{-1},\qquad q'(x)=x^tAx,\qquad
 X'=\{q'=1\},\qquad D'=X'\cap\{x_1x_2x_3x_4=0\}.
$$
We write \(\Omega\) for the determinant form of Section~\ref{sec:geo} on
the ambient space. We will construct a relative cycle on \(X'\) over
which the integral of \(\Omega\) has nonzero real part. By
Section~\ref{sec:list} the form \(q'\) has signature \((3,1)\), and the
natural candidate is the part of the hyperboloid \(q'=-1\) in the
positive orthant. The difficulty is that this set need not be compact.
For instance, if \(\alpha=\gamma=\pi/3\) and \(\beta=3\pi/7\), an
embedding sends \(\cos\beta\) to \(\cos(\pi/7)\). The principal minor of
\(G'\) on the first three indices becomes \(3/4-\cos^2(\pi/7)<0\). Then
\(A_{44}>0\), and the fourth coordinate ray does not meet \(q'=-1\). We
therefore truncate the orthant.

\begin{lemma}\label{lem:A}
The matrix \(A\) has the following properties.
\begin{enumerate}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item[\rm(a)] All off-diagonal entries of \(A\) are negative.
\item[\rm(b)] No diagonal entry of \(A\) vanishes, and at least one is
negative.
\item[\rm(c)] \(A_{ii}A_{jj}-A_{ij}^2<0\) for \(i\ne j\).
\end{enumerate}
\end{lemma}
\begin{proof}
For a path with successive off-diagonal entries \(-a,-b,-c\), the
entries above the diagonal of the adjugate of \(G'\), read by rows, are
$$
 a(1-c^2),\quad ab,\quad abc,\quad b,\quad bc,\quad c(1-a^2).
$$
For a star, the adjugate entries joining the center to the leaves are
the absolute values of the corresponding edge entries, and those joining
two leaves are the pairwise products of these absolute values. All of
these numbers are positive, and dividing by \(\det G'<0\) gives (a). The
entry \(A_{jj}\) is the principal minor of \(G'\) obtained by deleting
the index \(j\), divided by \(\det G'\). These minors are conjugates of
the corresponding minors of \(G\), which are positive, so none of them
vanishes. By the deletion argument of Section~\ref{sec:list} at least
one of them is positive, which gives (b). Finally
\(A_{ii}A_{jj}-A_{ij}^2\) is the complementary principal minor of
\(G'\) divided by \(\det G'\). That minor has the form \(1-g^2\) with
\(|g|<1\), which gives (c).
\end{proof}

Let \(I=\{j:A_{jj}>0\}\). In the positive orthant we impose one cut for
each \(j\in I\) and set
$$
 K_0=\{x\in\R^4:\ x_i\ge0\text{ for all }i,\ (Ax)_j\le0\text{ for } j\in I\}.
$$

\begin{lemma}\label{lem:cone}
The cone \(K_0\) has nonempty interior, and \(q'(x)<0\) for every nonzero
\(x\in K_0\). If \(x\) is a nonzero point of \(K_0\) with \((Ax)_j=0\)
for some \(j\in I\), then \(x_j>0\) and \((Ax)_i<0\) for all \(i\ne j\).
\end{lemma}
\begin{proof}
Let \(e_k\) denote the \(k\)th coordinate vector, and choose \(k\) with
\(A_{kk}<0\). By Lemma~\ref{lem:A} the vector \(Ae_k\) is strictly
negative, so a small positive perturbation of \(e_k\) is interior to
\(K_0\). Now let \(x\) be a nonzero point of \(K_0\). All entries of
\(Ax\) are nonpositive, and strictly negative outside \(I\), where the
whole row of \(A\) is negative. Equality at a cut \(j\) forces
\(x_j>0\), since \(A_{jj}x_j\) is the only nonnegative term in
\((Ax)_j\) and the others do not all vanish when \(x_j=0\). Two cuts
\(i,j\) cannot be equalities together. Indeed, we would then have
\(A_{ii}x_i\ge |A_{ij}|x_j\) and \(A_{jj}x_j\ge |A_{ij}|x_i\) with
\(x_i,x_j>0\), contrary to part~(c) of Lemma~\ref{lem:A}. This proves
the last assertion. Finally
$$q'(x)=\sum_jx_j(Ax)_j\le0.$$
Equality would force \(x\) to be supported on indices \(j\in I\) with
\((Ax)_j=0\), hence on a single such index, and there
\((Ax)_j=A_{jj}x_j>0\), a contradiction.
\end{proof}

It follows by radial projection from \(K_0\cap S^3\) that
$$C=K_0\cap\{q'=-1\}$$
is compact with nonempty interior in the quadric. The integral of
\(\Omega\) over \(C\) is real and nonzero, since the radial vector is
everywhere transverse to the quadric. The boundary of \(C\) consists of
faces in the walls \(x_i=0\) and of the cut faces
\(P_j=C\cap\{(Ax)_j=0\}\) for \(j\in I\). By Lemma~\ref{lem:cone} the cut
faces are disjoint, and the boundary of \(P_j\) lies in the walls
\(x_i=0\) with \(i\ne j\).

To each cut face we attach the chain
$$
 z(t,p)=(\cos t)\,p+i(\sin t)\,e_j/\sqrt{A_{jj}},
 \qquad p\in P_j,\quad 0\le t\le\pi/2 .
$$
Since \(p^tAe_j=0\), we have \(q'(z)=-1\). We orient the chain so that
its end at \(t=0\) cancels \(P_j\). At the other end it collapses to a
point on the walls, and each of its sides stays in the wall where it
began. For tangent vectors \(v,w\) to \(P_j\) we have
$$
 \det(z,\partial_tz,\cos t\,v,\cos t\,w)
 =\frac{i\cos^2 t}{\sqrt{A_{jj}}}\det(p,e_j,v,w).
$$
Thus the integrals of \(\Omega\) over the attached chains are purely
imaginary. Applying \(x\mapsto ix\) to the resulting chain puts it in
\(X'\) with boundary in \(D'\), and it preserves the integral since
\(i^4=1\). We obtain a relative period whose real part is nonzero.

Now choose \(B\in\GL_4(\C)\) with \(BB^t=G'\). Then \(q'(By)=|y|^2\) for
real \(y\), so \(BS^3\) is a closed cycle on \(X'\). The integral of
\(\Omega\) over it is \(2\pi^2\det B\), which is purely imaginary and
nonzero since \((\det B)^2=\det G'<0\). The ratio of the two periods is
therefore not real. By Proposition~\ref{prop} the number \(F(T)\) is not
algebraic, hence not rational. This proves that (i) implies (ii) and
completes the proof of Theorem~\ref{thm}, assuming
Proposition~\ref{prop}.

\section{Five rational fractions and a flat bundle}\label{sec:family}
For \(0<t<1\), let \(T(t)\) be the tetrahedron with
\(\theta_{12}=\theta_{34}=\pi/3\), \(\theta_{23}=\pi t\) and the other
three dihedral angles equal to \(\pi/2\). By \eqref{det} the determinant
of its Gram matrix is \(9/16-\cos^2(\pi t)\), so \(T(t)\) exists
precisely when \(|\cos(\pi t)|<3/4\). We call such \(t\) admissible and
put \(F(t)=F(T(t))\).

\begin{corollary}\label{cor:five}
The volume fraction \(F(t)\) takes the following values.
$$
 \renewcommand{\arraystretch}{1.35}
 \begin{array}{c|ccccc}
 t & 1/4 & 1/3 & 1/2 & 2/3 & 3/4 \\ \hline
 \pi t & 45^\circ & 60^\circ & 90^\circ & 120^\circ & 135^\circ\\
 F(t) & 1/1152 & 1/120 & 1/36 & 1/20 & 73/1152
 \end{array}
$$
Under Hypotheses~A and~B, the fraction \(F(t)\) is transcendental for
every other admissible rational \(t\).
\end{corollary}

\begin{proof}
For \(t\ne1/2\) the graph of \(T(t)\) is a path, and by the list in
Section~\ref{sec:list} condition (ii) holds only for
\(t=1/4,1/3,2/3,3/4\). One can also see this directly. If \(t\) has
reduced denominator \(m\ge5\), a cyclotomic automorphism takes
\(e^{2\pi it}\) to \(e^{2\pi i/m}\). Since
\(\cos^2(\pi t)=(1+\cos(2\pi t))/2\), this gives a conjugate determinant
\(9/16-\cos^2(\pi/m)<0\). The last assertion now follows from
Theorem~\ref{thm}.

For \(t=1/4\) and \(t=1/3\) the tetrahedra are fundamental chambers for
the reflection groups \(F_4\) and \(A_4\), of orders \(1152\) and
\(120\) respectively \cite{H}. At \(t=1/2\) there are two independent
sectors, each of probability \(1/6\). To find the other two values, let
\(S_j\) be the sign of \(y\cdot n_j\) for a uniform point \(y\) of
\(S^3\). Reversing the first two normals replaces \(t\) by \(1-t\).
Subtracting the indicator functions of the two chambers and taking
expectations gives
$$
 F(t)-F(1-t)=\tfrac18\,\mathbb E[(S_1+S_2)(1+S_3)(1+S_4)]
 =\tfrac18\,\mathbb E[S_2S_3]=\tfrac{2t-1}{8}.
$$
Here the products of an odd number of signs average to zero by antipodal
symmetry, and the other pairs of normals are orthogonal. The probability
that \(S_2=S_3\) is \(t\), by the angle of the corresponding sector.
This gives the values at \(t=2/3\) and \(t=3/4\).
\end{proof}

We now look more closely at \(T=T(3/5)\), whose angles are
\(60^\circ,108^\circ,60^\circ\), and write \(F=F(3/5)\). The entry
\(G_{23}=(\sqrt5-1)/4\) becomes \(-\cos(\pi/5)\) under conjugation, and
the determinant changes from \((3+2\sqrt5)/16\) to \((3-2\sqrt5)/16\).
The principal minors of order three remain positive since
\(\cos^2(\pi/5)<3/4\). Thus \(G'=\sigma G\), and the set \(C\) of
Section~\ref{sec:negative} needs no cuts.

\begin{proposition}\label{prop:bundle}
There is a flat \(\SO(4)\) bundle on a closed hyperbolic three-manifold
whose secondary Euler invariant is \(\pm NF\) modulo \(\Z\) for a
positive integer \(N\). Under Hypotheses~A and~B this invariant has
infinite order.
\end{proposition}
\begin{proof}
We give a direct construction, since Thurston's theorem allows
exceptions. The sheet of \(q'=-1\) containing \(C\) is a model of
\(\HH^3\). The columns of \(G'\) are the inward unit normals to the
faces of \(C\) with respect to \(q'\), and their Gram matrix is \(G'\).
Hence \(C\) has dihedral angles \(60^\circ,36^\circ,60^\circ\) and three
right angles. By the Poincar\'e polyhedron theorem the reflections in
its faces generate a Coxeter group \(W\) with fundamental domain \(C\).
We send the generators of \(W\) to the corresponding reflections of
\(T\). The only angle that changes is \(\pi/5\), which becomes
\(3\pi/5\). The new product of reflections is a rotation through
\(6\pi/5\), so its fifth power is still the identity. All Coxeter
relations are preserved, and we obtain a homomorphism
\(\rho:W\to\mathrm O(4)\).

By Selberg's lemma there is a torsion-free orientation-preserving
subgroup \(\Gamma<W\) of finite index \(N=[W:\Gamma]\). Each generating
reflection reverses orientation in both spaces, so \(\rho\) restricts to
a representation \(\Gamma\to\SO(4)\). This defines a flat bundle on the
closed manifold \(\Gamma\backslash\HH^3\). In the coordinates of
Section~\ref{sec:geo}, the map \(f(x)=x/\sqrt{q(x)}\) carries \(C\)
diffeomorphically onto \(T\). We extend it by \(f(wx)=\rho(w)f(x)\) for
\(w\in W\) and \(x\in C\). Since \(f\) takes each face of \(C\) into the
fixed set of the corresponding reflection, the extensions agree on
shared faces. This equivariant map defines a piecewise smooth section of
the unit sphere bundle.

By \cite[(8.11)]{CS}, integrating the normalized volume form of the
fiber over this section gives the invariant modulo \(\Z\). The chamber
\(C\) contributes \(\pm F\), depending on the orientation. Each
reflection reverses both orientations, so the other \(N-1\) chambers
contribute the same amount. Thus the invariant is \(\pm NF\) modulo
\(\Z\). By Corollary~\ref{cor:five} it has infinite order under the two
hypotheses.
\end{proof}

\section{The two arithmetic inputs}\label{sec:inputs}
We now state the two results of OpenAI on which Theorem~\ref{thm}
depends. The first turns linear relations among periods into a statement
about a Galois representation. We use the second to lift a splitting of
that representation to a motive over a number field, where we can change
the embedding.

Fix a number field \(K\subset\C\). For a cohomology group \(U\) defined
over \(K\), we write \(U_{\dR}\) for its algebraic de Rham realization
over \(K\), \(U_B\) for its rational Betti realization and \(U_p\) for
its \(p\)-adic \'etale realization. The latter carries an action of
\(G_K=\Gal(\overline{\Q}/K)\), and comparison identifies \(U_p\) with
\(U_B\otimes\Q_p\) as a vector space. After extension of scalars to
\(\C\), we write
$$
 P:U_{\dR}\otimes_K\C\ \longrightarrow\ U_B\otimes_\Q\C
$$
for the comparison given by integration. In a basis of forms \(\eta_j\)
and the Betti basis dual to rational cycles \(\gamma_i\), we have
\(P_{ij}=\int_{\gamma_i}\eta_j\). Thus \(P=c_U^{-1}\) in the notation of
\cite{P}.

At a number field point, a \emph{compatibly presented system} in the
sense of \cite[\S8.1]{P} is obtained by sums, tensor products and
subquotients from Tate objects, the cohomology of smooth quasi-projective
varieties and their cohomology relative to smooth divisors. The
subobjects must correspond under comparison in the rational mixed Hodge,
filtered algebraic de Rham and \(2\)-adic Galois realizations. In our
application the system will be a summand cut out by algebraic maps.

\begin{hypothesisA}[Period orbit bound {\cite[Theorem~7.3, p.~41]{P}}]
Let \(U\) be a compatibly presented system over \(K\). In a rational
Betti basis, the identity component of the Zariski closure of the image
of \(G_K\) on \(U_2\) is defined over \(\Q\). Denote this rational group
by \(H\). For any polynomial \(f\) over \(\overline{\Q}\) in the matrix
entries,
$$
 f(P)=0\quad\Longrightarrow\quad f(gP)=0
 \quad\text{for every }g\in H(\C).
$$
In particular,
\(\operatorname{trdeg}_{\overline{\Q}}\overline{\Q}(P)\ge\dim H\).
\end{hypothesisA}

In \cite{P} the group \(H\) is denoted \(G\). We use Hypothesis~A only
for linear relations, through the following consequence.

\begin{lemma}\label{lem:line}
Assume Hypothesis~A, and suppose that a column \(v\) of \(P\) equals
\(cw\) with \(c\in\C^\times\) and \(0\ne w\in U_B\otimes\overline{\Q}\).
Then \(H\) preserves the line spanned by \(w\). Suppose further that
this line projects isomorphically onto a rational one-dimensional
\(H\)-quotient \(L\) of \(U_B\), and that there is no nonzero \(H\)-map
from \(L\) to the kernel of the projection, even over \(\overline{\Q}\).
Then the line is defined over \(\Q\).
\end{lemma}
\begin{proof}
Every algebraic row \(\ell\) with \(\ell w=0\) satisfies \(\ell v=0\).
This is a linear relation over \(\overline{\Q}\) among the entries of
\(P\), so Hypothesis~A gives \(\ell gv=0\) for every \(g\in H(\C)\).
Since \(w\) is algebraic, these rows cut out the line spanned by \(w\),
and so \(H\) preserves this line. Under the further assumptions the line
is the image of an \(H\)-equivariant section of the projection, defined
over \(\overline{\Q}\). Two such sections differ by an \(H\)-map from
\(L\) to the kernel, so the section is unique. As \(H\) and the
projection are defined over \(\Q\), this unique section is fixed by
Galois and is therefore rational.
\end{proof}

We apply Lemma~\ref{lem:line} once, in Section~\ref{sec:proof}, to the
system \(U=H^3(X,D)\) and to the column of \(P\) formed by the integrals
of the determinant form over the sixteen chambers. Since \(D\) has
crossings, we first show in Lemma~\ref{lem:projector} that
\(H^3(X,D)\) is a compatibly presented system.

\begin{hypothesisB}[\'Etale realization and integral extensions
{\cite[Lemma~3.1, p.~7]{Z}}]
For every number field \(K\subset\overline{\Q}\) and every prime \(p\),
\(p\)-adic realization is an exact tensor functor from rational mixed
Tate motives over \(K\) to continuous \(G_K\)-representations. Its
underlying vector spaces identify functorially with the Betti ones
tensored with \(\Q_p\). For finite diagrams built from cochains of
smooth separated \(K\)-schemes of finite type, realization and
comparison agree with the usual \'etale and singular constructions
already on the diagrams, before forming total complexes.

Suppose an extension of \(\Q(0)\) by \(\Q(j)\), \(j\ge1\), comes from
\(z\in H^1_{\mot}(K,\Z(j))\). Its \(p\)-adic class lifts to a class
\(\widetilde z\in H^1(K,\Z_p(j))\) satisfying
$$
 \widetilde z\bmod p^a=\operatorname{cl}_{\et}(z\bmod p^a)
 \quad\text{in }H^1(K,\Z/p^a(j))\qquad(a\ge1).
$$
The usual integral Betti generator of \(\Q(j)\) maps to a basis of
\(\Z_p(j)\). Here \(\Z_p(j)\) is the \(j\)th cyclotomic twist, and the
groups on the \'etale side are continuous Galois cohomology.
\end{hypothesisB}

In \cite{Z} the number field is denoted \(F_0\), the twist \(n\) and the
motivic class \(c\). We use Hypothesis~B with \(p=2\), in three places
in Section~\ref{sec:proof}. Its assertion on diagrams identifies the
\(2\)-adic realization of the motive \(H^3(X,D)\) with the relative
\'etale cohomology on which \(H\) acts. Its assertion on extensions
yields Lemma~\ref{lem:detect}, which we use to lift the Galois-stable
line obtained from Lemma~\ref{lem:line} to a summand of the motive. Its
comparison with the Betti realization then identifies the Betti line of
this summand.

Lemmas~\ref{lem:projector} and~\ref{lem:detect} are adapted from
\cite[Lemmas~3.3 and~4.1]{Z}, which treat a different pair and
extensions over the field \(\Q(i)\). We prove them in the form we need,
so Theorem~\ref{thm} depends on \cite{P} and \cite{Z} only through
Hypotheses~A and~B.

The two hypotheses differ in nature. The proof of Hypothesis~B in
\cite[Appendix~A]{Z} cites only earlier literature and makes no use of
\cite{P}. The proof of Hypothesis~A in \cite{P} rests on further
preprints from the same release, which are described in
\cite[\S1]{P}. Thus the dependence of Theorem~\ref{thm} on the new
methods of that release is through Hypothesis~A.

We record the status of the Lean formalizations that accompany \cite{P}
and \cite{Z}. OpenAI's scope note \cite{L} explicitly excludes the general monodromy
theorem in Hypothesis~A from its Lean Comparator statements. For \cite{Z}
the release includes a
\repo{lean/OAI/NumberTheory/Transcendence/MixedTate/HoffmanBasis.lean\#L13-L17}{Lean
proof of the algebraic independence of \(\pi,\zeta(3),\zeta(5),\ldots\)}.
The input we need is the realization lemma, Hypothesis~B, and we could
not identify a Lean proof of that lemma in this generality.
Theorem~\ref{thm} is conditional on both statements as given in the
preprints.

\section{Proof of Proposition~\ref{prop}}\label{sec:proof}
Throughout this section we assume Hypotheses~A and~B. Choose a finite
extension \(K\subset\C\) of \(k\) over which all the quadrics below
split. In the category \(\MT(K)\) of rational mixed Tate motives
\cite{DG}, we write \(W_i\) for the part of weight at most \(i\). The
Tate line \(\Q(-j)\) has weight \(2j\), and \(M(j)\) means
\(M\otimes\Q(j)\). We write \(D_j=X\cap\{x_j=0\}\) and
\(D_I=\bigcap_{j\in I}D_j\).

\begin{lemma}\label{lem:weights}
The relative cohomology \(M=H^3(X,D)\) belongs to \(\MT(K)\), with
\begin{equation}\label{graded}
 0\subset W_0\subset W_2\subset M,\qquad
 W_0\simeq\Q(0)^5,\quad W_2/W_0\simeq\Q(-1)^{10},\quad
 M/W_2\simeq\Q(-2).
\end{equation}
The last projection is the natural map \(M\to H^3(X)\).
\end{lemma}
\begin{proof}
The relative complex is obtained by alternating restrictions along
$$
 X,\qquad \coprod_{|I|=1}D_I,\qquad
 \coprod_{|I|=2}D_I,\qquad \coprod_{|I|=3}D_I.
$$
These are unions of smooth affine quadrics, since every principal
submatrix of \(G^{-1}\) is nonsingular. The smooth projective
compactifications and their sections at infinity are split quadrics.
Their cell decompositions and the Gysin sequence show that the affine
quadrics are mixed Tate, with reduced cohomology only in the top degree.
In dimensions \(3,2,1,0\) the respective groups are
\(\Q(-2),\Q(-1),\Q(-1),\Q(0)\). The \(1,4,6,4\) copies of these groups
all occur in total degree three. The constants form the augmented
cochain complex of the boundary of a tetrahedron, giving one more copy
of \(\Q(0)\) in that degree. Thus the contributions in weights
\(0,2,4\) have ranks \(4+1\), \(4+6\) and \(1\) respectively, which
gives \eqref{graded}. Hypothesis~B identifies the \(2\)-adic realization
of this complex with the usual relative cohomology.
\end{proof}

Compatibly presented systems involve cohomology relative to smooth
divisors only, whereas \(D\) has crossings. To apply Hypothesis~A to
\(M\) we adapt \cite[Lemma~3.3]{Z}. Adjoin to \(X\) four pairs
\((u_j,v_j)\) with \(u_jv_j=x_j\), and let \(Y\) be the resulting
variety. Let \(e_j:Y\to Y\) replace only \((u_j,v_j)\) by \((1,x_j)\).

\begin{lemma}\label{lem:projector}
The variety \(Y\) is smooth, the maps \(e_j\) are commuting retractions,
and
\begin{equation}\label{projector}
 E=\prod_{j=1}^4(1-e_j^*),\qquad E H^7(Y)\simeq M(-4),
\end{equation}
compatibly with the Betti, de Rham and \(2\)-adic realizations. In
particular \(M\) is a compatibly presented system.
\end{lemma}
\begin{proof}
The variety \(Y\) is smooth since the coordinates \(x_j\) that vanish at
a point of \(X\) have independent differentials there. Let \(Y_D\) be
the inverse image of \(D\). Over each \(D_I\) some \(u_jv_j\) vanishes,
so one can contract this pair to the origin and then move it to
\((1,0)\). Thus \(e_j\) is homotopic to the identity there. The
Mayer--Vietoris sequence gives \(EH^*(Y_D)=0\), so we can compute the
image of \(E\) relative to \(Y_D\).

Restriction to the open set where all \(u_j\ne0\) preserves the relative
cohomology. To see this, compare the direct images on \(X\) of the two
relative complexes. They agree off \(D\). Over a small polydisk centered
on \(D\), contract the vanishing \(x_j\) by \(t^2\) and scale the
corresponding pairs by \(t\), as \(t\) decreases from one to zero. For
the other factors keep \(u_j\) fixed and set \(v_j=x_j/u_j\). On the
open set, contract the same \(x_j\) and do the latter for all factors.
Thus both relative direct images vanish on \(D\).

The open pair is \((X,D)\times\Gm^4\), where
\(\Gm=\mathbb A^1\setminus\{0\}\). On its \(j\)th torus factor
\(1-e_j^*\) kills the constants and selects \(H^1(\Gm)=\Q(-1)\). This
proves \eqref{projector} by the K\"unneth formula. All the maps respect
the three realizations, so we may twist back.
\end{proof}

\begin{lemma}\label{lem:detect}
For \(j=1,2\) the realization map
$$
 \Ext^1_{\MT(K)}(\Q(0),\Q(j))\longrightarrow H^1(K,\Q_2(j))
$$
is injective.
\end{lemma}
\begin{proof}
Put \(A_j=H^1_{\mot}(K,\Z(j))\). The source is \(A_j\otimes\Q\)
\cite[\S\S1.1, 1.6]{DG}. As in \cite[Lemma~4.1]{Z}, the coefficient
sequence and the Beilinson--Lichtenbaum comparison
\cite[Theorems~6.16--6.17]{V} give
$$
 A_j/2^a A_j\hookrightarrow H^1_{\mot}(K,\Z/2^a(j))\simeq H^1(K,\Z/2^a(j)).
$$
After clearing denominators, represent a class in the kernel by
\(z\in A_j\). An integral cocycle for the class \(\widetilde z\) of
Hypothesis~B has the form \(\sigma\mapsto\sigma t-t\) for some
\(t\in\Q_2(j)\). Choose \(b\) with \(2^bt\) integral. Then
\(2^b\widetilde z\) vanishes modulo every \(2^a\), so the displayed
injection puts \(2^bz\) in \(\bigcap_a2^aA_j\).

It remains to show that this intersection is torsion. For
\(A_1=K^\times\) its elements have valuation zero at every finite place.
They are thus units, and the unit theorem applies. For \(A_2\) we use
finite generation. In the spectral sequence \cite[Theorem~13.6]{FS}
$$
 E_2^{p,q}=H^{p-q}_{\mot}(K,\Z(-q))\ \Longrightarrow\ K_{-p-q}(K),
$$
the term \(A_2=E_2^{-1,-2}\) survives to \(E_\infty\). Indeed, the
targets of the outgoing differentials have \(p>0\) and vanish by
dimension, and the only possible sources of incoming differentials are
\(H^{-2}_{\mot}(K,\Z(1))\) and \(H^{-4}_{\mot}(K,\Z(0))\), which are
both zero. Thus \(A_2\) is a subquotient of \(K_3(K)\). This group is
finitely generated by Quillen's theorems on rings of integers and
localization, since \(K_2\) of a finite field vanishes.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop}]
Suppose that \(F(T)\) is algebraic. Choose a de Rham basis of \(M\)
whose first element is \([\omega]\), and the Betti basis dual to the
chambers. By Section~\ref{sec:geo} the first column of the period matrix
is \(v=cw\) with \(w\in M_B\otimes\overline{\Q}\) and
\(w([X(\R)])=1\). Thus the line spanned by \(w\) maps isomorphically
onto \(H^3(X)_B\). The projection is \(H\)-equivariant by functoriality
and Zariski closure.

Enlarge \(K\) so that the \(2\)-adic Galois image lies in \(H\), the
identity component of its Zariski closure. The cyclotomic character has
infinite image, so its powers \(-2,-1,0\) are distinct. Hence there is
no nonzero Galois map from the quotient \(M/W_2\) to \(W_2\) over
\(\overline{\Q}_2\), and no such \(H\)-map over \(\overline{\Q}\). By
Lemmas~\ref{lem:projector} and~\ref{lem:line} the line is rational. Its
normalization gives \(w\in M_B\), and \(F(T)=w([T])\) is rational. We
also obtain a Galois section of \(M_2\to\Q_2(-2)\) with image
\(\Q_2w\).

We now lift this section to a motive. First take the section modulo
\(W_0\). The extension \(M/W_0\to\Q(-2)\) has kernel \(\Q(-1)^{10}\).
Twisting by \(\Q(2)\) and using Lemma~\ref{lem:detect} with \(j=1\)
gives a motivic section. Pull back \(M\) along that section to get an
extension of \(\Q(-2)\) by \(W_0\). Distinct Tate characters admit no
nonzero maps, so the Galois section modulo \(W_0\) is unique, and our
original Galois section therefore lifts to this pullback. Twisting again
and using Lemma~\ref{lem:detect} with \(j=2\) splits this last
extension. By the same uniqueness the \(2\)-adic line of the resulting
summand is \(\Q_2w\), so by the comparison in Hypothesis~B its
rational Betti line is \(\Q w\).

Since \(v=cw\), comparison puts \([\omega]\) in the de Rham line of this
summand over \(\C\), hence already over \(K\). Extend the given
embedding \(\sigma:k\hookrightarrow\R\) to an embedding of \(K\) in
\(\C\). Comparison at this embedding takes the same de Rham line to the
complexification of a rational Betti line. Thus all the conjugate
periods are rational multiples of one nonzero number.
\end{proof}

\begingroup
\fontsize{9.1}{10.4}\selectfont
\setlength{\parskip}{0pt}
\renewcommand{\refname}
\endgroup

{\large References}
\begin{thebibliography}{DG}
\setlength{\itemsep}{1.2pt}
\setlength{\parskip}{0pt}
\bibitem[CS]{CS} J. Cheeger and J. Simons,
\href{https://math.mit.edu/juvitop/pastseminars/notes_2019_Fall/cheeger-simons.pdf}{Differential characters and geometric invariants},
Lecture Notes in Math. \textbf{1167} (1985), 50--80.
\bibitem[DG]{DG} P. Deligne and A. B. Goncharov,
\href{https://arxiv.org/abs/math/0302267}{Groupes fondamentaux motiviques de Tate mixte},
Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{38} (2005), 1--56.
\bibitem[D]{D} J. L. Dupont,
\href{https://webusers.imj-prg.fr/~julien.marche/Ref_GL_GT/Dupont_Scissors_congruences.pdf}{Scissors congruences, group homology and characteristic classes},
World Scientific, 2001.
\bibitem[DS]{DS} J. L. Dupont and C.-H. Sah,
\href{https://doi.org/10.1007/978-1-4612-1340-6_3}{Three questions about simplices in spherical and hyperbolic \(3\)-space},
in \emph{The Gelfand Mathematical Seminars, 1996--1999}, Birkh\"auser, 2000, 49--76.
\bibitem[FS]{FS} E. M. Friedlander and A. Suslin,
\href{https://doi.org/10.1016/S0012-9593(02)01109-6}{The spectral sequence relating algebraic \(K\)-theory to motivic cohomology},
Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{35} (2002), 773--875.
\bibitem[G]{G} A. B. Goncharov,
\href{https://doi.org/10.1090/S0894-0347-99-00293-3}{Volumes of hyperbolic manifolds and mixed Tate motives},
J. Amer. Math. Soc. \textbf{12} (1999), 569--618.
\bibitem[H]{H} J. E. Humphreys,
\href{https://doi.org/10.1017/CBO9780511623646}{Reflection groups and Coxeter groups},
Cambridge University Press, 1990.
\bibitem[KR]{KR} A. Kolpakov and S. Robins,
\href{https://arxiv.org/abs/1811.06598}{Spherical tetrahedra with rational volume, and spherical Pythagorean triples},
Math. Comp. \textbf{89} (2020), 2031--2046.
\bibitem[P]{P} OpenAI,
\oai{Monodromy-and-algebraic-relations-among-periods}{Monodromy and algebraic relations among periods},
Dec.~11, 2026 edition, Thm.~7.3.
\bibitem[Z]{Z} OpenAI,
\oai{Algebraic-independence-of-odd-zeta-values}{Algebraic independence of odd zeta values},
Dec.~11, 2026 edition, Lemma~3.1.
\bibitem[L]{L} OpenAI,
\repo{lean/docs/382.md}{Arithmetic tensor geometry, periods and transcendence},
Lean scope note~382, Dec.~12, 2026.
\bibitem[S]{S} D. Eisenbud and H. Rossi,
\href{https://slmath-production-assets.sfo3.digitaloceanspaces.com/attachments/media/news/emissary/June1998partial.pdf}{Interview with Jim Simons},
\emph{MSRI Emissary}, June 1998, p.~6.
\bibitem[V]{V} V. Voevodsky,
\href{https://doi.org/10.4007/annals.2011.174.1.11}{On motivic cohomology with \(\Z/l\)-coefficients},
Ann. of Math. (2) \textbf{174} (2011), 401--438.
\end{thebibliography}
\end{document}